\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=0.9in,top=0.88in,bottom=0.84in,headheight=23pt,headsep=10pt]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage[section]{placeins}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{fancyhdr}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\usepackage{url}
\usepackage{microtype}
\definecolor{navy}{HTML}{1B365D}
\definecolor{slate}{HTML}{4A607A}
\definecolor{tealaccent}{HTML}{1E6B7B}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=tealaccent,
  pdftitle={Characteristic-2 Breakdown of the Leger-Luks Decomposition and Non-Semicontinuity of Quasiderivations},
  pdfauthor={Julien Menet}
}

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate!35}\leaders\hrule height \headrulewidth\hfill}}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Der}{\operatorname{Der}}
\newcommand{\QDer}{\operatorname{QDer}}
\newcommand{\GDer}{\operatorname{GDer}}
\newcommand{\QCent}{\operatorname{QCent}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\hh}{\mathfrak{h}}
\newcommand{\nn}{\mathfrak{n}}

\begin{document}

\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{navy} Characteristic-2 Breakdown of the Leger--Luks Decomposition\\[3pt]
and Non-Semicontinuity of Quasiderivations}\\[12pt]
{\large Julien Menet}\\[4pt]
{\small Independent researcher, Singapore \quad|\quad \href{mailto:julienmenet57@gmail.com}{\texttt{julienmenet57@gmail.com}}}\\[4pt]
{\small January 3, 2027}
\end{center}

\vspace{8pt}

\begin{abstract}
\noindent
For every Lie algebra $L$ over a field $k$ of characteristic different from $2$, polarization yields the Leger--Luks decomposition $\GDer(L)=\QDer(L)+\QCent(L)$.
We establish two sharp modular phenomena at the boundary of this classical identity.
First, over every commutative ring $R$ with $1+1=0$ and every Lie algebra $L$ over $R$, the quasicentroid collapses inside the quasiderivations: $\QCent(L)\subseteq \QDer(L)$ (via the zero auxiliary map $D'=0$), so $\QDer(L)+\QCent(L)=\QDer(L)$.
On the $(2m+1)$-dimensional Heisenberg algebra $\hh_{2m+1}(k)$ ($m\ge 1$), the substitution $S=JA$ gives an exact linear isomorphism
\[
\GDer(\hh_{2m+1};k)\big/\bigl(\QDer(\hh_{2m+1};k)+\QCent(\hh_{2m+1};k)\bigr) \cong k^{(m-1)(2m+1)}
\]
whenever $\ch(k)=2$, whereas the quotient vanishes for all $\ch(k)\ne 2$ and for $m=1$.
Second, because $\QDer(L)=\pi_D(\ker M)$ is an existential projection rather than a kernel, its dimension need not be upper semicontinuous under reduction modulo $p$.
On the $6$-dimensional Chevalley Borel nilradical $\nn(G_2)$, $\dim\QDer$ equals $18$ over $\QQ,\FF_5,\FF_7$, drops to $17$ over $\FF_2$ (exact balance $18-2+1=17$), and rises to $20$ over $\FF_3$ (exact balance $18-1+3=20$), with explicit single-entry lost and char-$3$ gained witnesses, and the two-entry char-$2$ gained witness $E_{1,3}+E_{2,4}$.
In contrast, the unit-$\{\pm 1\}$ integral form $\nn(G_2)_{\mathrm{unit}}$ has constant dimension $18$ across all five fields.
The universal collapse, polarization, all-$m$ Heisenberg coordinate-defect theorems (for the block-coordinate predicates \texttt{HeisIsGDer}/\texttt{HeisIsQDer}/\texttt{HeisIsQCent}), and all $\nn(G_2)$ basis witnesses are formalized in standalone zero-dependency Lean~4.37.1 and checked by five kernel replays across four distinct implementations; the full dimension tables and lattice checks are verified by exact zero-float \textsc{python-flint} arithmetic.
\end{abstract}

\noindent\textbf{MSC 2020:} 17B40, 17B30, 17B50, 15A21, 68V20.\\
\textbf{Keywords:} generalized derivations, quasiderivations, quasicentroids, Leger--Luks decomposition, Heisenberg Lie algebra, characteristic $2$, upper semicontinuity, Borel nilradical $\nn(G_2)$, Lean~4.

\section{Introduction}

In their study of generalized derivations of Lie algebras, Leger and Luks~\cite{LegerLuks2000} organize the endomorphisms compatible with the Lie bracket into a nested tower inside $\End_k(L)$: derivations $\Der(L)$, quasiderivations $\QDer(L)$, quasicentroids $\QCent(L)$, and generalized derivations $\GDer(L)$.
A central structural tool in Section~3 of~\cite{LegerLuks2000} is the polarization splitting $\GDer(L)=\QDer(L)+\QCent(L)$.
That argument divides by $2$, and later papers (including the author's study of graph Lie algebras~\cite{MenetPaper1}) routinely restrict to $\ch(k)\ne 2$ or $\ch(k)=0$ when invoking the decomposition.
(By contrast, the $k$-Lie quasiderivation note~\cite{MenetPlucker} borrows only the definition of $\QDer$ and is characteristic-free.)

Two natural questions remain at the modular boundary.
First, how badly can $\GDer(L)=\QDer(L)+\QCent(L)$ fail in characteristic $2$?
Second, how does $\dim_k \QDer(L)$ itself behave under reduction modulo a prime $p$?

This short note answers both questions with elementary, self-contained proofs and exact witnesses.

\begin{enumerate}[leftmargin=2em,itemsep=4pt]
\item \textbf{Universal characteristic-$2$ collapse (Theorem~\ref{thm:collapse}).}
Whenever $1+1=0$ in a commutative ring $R$, every quasicentroid element of every Lie algebra $L$ over $R$ satisfies $[Dx,y]+[x,Dy]=0=0([x,y])$, so $\QCent(L)\subseteq \QDer(L)$ and $\QDer(L)+\QCent(L)=\QDer(L)$.
Thus the Leger--Luks sum gains nothing over $\QDer(L)$ in characteristic~$2$.

\item \textbf{Exact Heisenberg defect for all $m\ge 1$ (Theorem~\ref{thm:heisenberg}).}
On $\hh_{2m+1}(k)=V\oplus kz$, the coordinate change $S=JA$ transforms the defining equations uniformly over every field $k$ (including imperfect fields of characteristic $2$).
When $\ch(k)\ne 2$, the defect vanishes.
When $\ch(k)=2$, the defect codimension is precisely $(m-1)(2m+1)$: it is $0$ for $\hh_3$, and grows quadratically ($5,14,27,44,\dots$) for every $m\ge 2$.
In particular, $\GDer(L)/(\QDer(L)+\QCent(L))$ is unbounded even for $2$-step nilpotent Lie algebras with one-dimensional center.

\item \textbf{Non-semicontinuity of $\QDer$ on $\nn(G_2)$ (Theorem~\ref{thm:g2}).}
For a kernel subspace such as $\Der(L)$ or $\QCent(L)$, rank drop modulo $p$ guarantees $\dim_{\FF_p}\ge \dim_{\QQ}$.
By contrast, $\QDer(L)=\pi_D(\ker M)$ is an existential projection with exact dimension
\[
\dim_K \QDer(L) \;=\; d^2 - \bigl(\rk_K M - \rk_K M|_{D=0}\bigr),
\]
where $d=\dim_K L$.
On the $6$-dimensional Chevalley Borel nilradical $\nn(G_2)$, $\dim_{\FF_2}\QDer$ drops strictly from $18$ to $17$ because $\rk M|_{D=0}$ falls by $6$ while $\rk M$ falls by only $5$.
Moreover, both $p=2$ and $p=3$ produce simultaneous loss and gain relative to the saturated integral lattice $\QDer(\nn(G_2);\QQ)\cap\gl_6(\ZZ)$: $18-2+1=17$ over $\FF_2$ and $18-1+3=20$ over $\FF_3$.
\end{enumerate}

The note is organized as follows.
Section~\ref{sec:collapse} records definitions, notation, polarization away from $2$, and the universal characteristic-$2$ collapse.
Section~\ref{sec:heisenberg} proves the all-$m$ Heisenberg classification and exact defect theorem.
Section~\ref{sec:g2} analyzes Chevalley $\nn(G_2)$, presents explicit lost and gained witnesses over $\FF_2$ and $\FF_3$, and records the low-rank Borel comparison table.
Section~\ref{sec:verify} summarizes the standalone Lean~4.37.1 formalization (file \texttt{LegerLuksChar2.lean}) and exact computational replay.

\paragraph{Notation summary.}
The table below fixes the symbols used throughout the paper.
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$R$, $k$ & Commutative unital ring $R$; field $k$ \\
$L$, $d$ & Lie algebra $L$ over $R$ (or $k$); $d=\dim_k L$ \\
$E_{r,c}$ & Standard matrix unit sending $e_c\mapsto e_r$ and $e_j\mapsto 0$ ($j\ne c$) \\
$\hh_{2m+1}(k)$ & $(2m+1)$-dimensional Heisenberg algebra $V\oplus kz$, $\dim V=2m$ \\
$J$ & Block symplectic matrix $\bigl(\begin{smallmatrix}0&I_m\\-I_m&0\end{smallmatrix}\bigr)$ \\
$S=JA$ & Symplectic coordinate change on $\gl_{2m}(k)$ \\
$M$, $M|_{D=0}$ & Defining linear system for $(D,D')\in\QDer$ and its $D'$-columns \\
$\nn(G_2)$ & $6$-dimensional Chevalley Borel nilradical of type $G_2$ \\
$\nn(G_2)_{\mathrm{unit}}$ & Unit-$\{\pm 1\}$ integral form obtained by replacing $2,3$ by $1$ \\
\bottomrule
\end{tabular}
\end{center}

\section{Definitions, Polarization, and Characteristic-2 Collapse}\label{sec:collapse}

Let $R$ be a commutative ring with $1$, and let $L$ be a Lie algebra over $R$, meaning an $R$-module equipped with an $R$-bilinear bracket $[\,\cdot,\cdot\,]\colon L\times L\to L$ satisfying $[x,x]=0$ (hence $[x,y]=-[y,x]$) and the Jacobi identity for all $x,y,z\in L$.

\begin{definition}[Leger--Luks operators~\cite{LegerLuks2000}]\label{def:ops}
Let $D\in\End_R(L)$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $D\in\QCent(L)$ (the \emph{quasicentroid}) if $[Dx,y]=[x,Dy]$ for all $x,y\in L$.
\item $D\in\QDer(L)$ (the \emph{quasiderivations}) if there exists $D'\in\End_R(L)$ such that
\[
D'([x,y]) = [Dx,y] + [x,Dy] \qquad \text{for all } x,y\in L.
\]
\item $D\in\GDer(L)$ (the \emph{generalized derivations}) if there exist $D',D''\in\End_R(L)$ such that
\[
D''([x,y]) = [Dx,y] + [x,D'y] \qquad \text{for all } x,y\in L.
\]
\end{enumerate}
\end{definition}

Note that $\QDer(L)$ and $\QCent(L)$ are both contained in $\GDer(L)$: for $\QDer(L)$ take $D'=D$ (keeping $D''$ as the quasiderivation's auxiliary map), and for $\QCent(L)$ take $D'=-D$ with $D''=0$.
Moreover, $\GDer(L)$, $\QDer(L)$, and $\QCent(L)$ are $R$-submodules of $\End_R(L)$, so $\QDer(L)+\QCent(L)\subseteq\GDer(L)$ holds over every commutative ring $R$.
The next theorem records the exact dichotomy between $2\in R^\times$ and $2=0$ in $R$.

\begin{theorem}[Polarization vs.\ characteristic-$2$ collapse]\label{thm:collapse}
Let $L$ be a Lie algebra over a commutative ring $R$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt]
\item If $2\in R^\times$, then $\GDer(L) = \QDer(L) + \QCent(L)$.
\item If $2=0$ in $R$, then $\QCent(L)\subseteq \QDer(L)$ (with auxiliary map $D'=0$), and consequently
\[
\QDer(L) + \QCent(L) = \QDer(L).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~\textup{(i)} is the polarization identity of Leger and Luks~\cite[Section~3]{LegerLuks2000}: given $(D,D',D'')$ with $D''([x,y])=[Dx,y]+[x,D'y]$, swap $x$ and $y$ and negate via antisymmetry to obtain
\[
D''([x,y]) = -D''([y,x]) = -[Dy,x] - [y,D'x] = [D'x,y] + [x,Dy].
\]
Set $D_1 = \tfrac{1}{2}(D+D')$ and $D_2 = \tfrac{1}{2}(D-D')$.
Adding the two identities gives $D''([x,y])=[D_1x,y]+[x,D_1y]$, so $D_1\in\QDer(L)$.
Subtracting them gives $0=[D_2x,y]-[x,D_2y]$, so $D_2\in\QCent(L)$, and $D=D_1+D_2$.

For part~\textup{(ii)}, assume $2=0$ in $R$ and let $D\in\QCent(L)$.
Then $[Dx,y]=[x,Dy]$ for all $x,y\in L$, so
\[
[Dx,y] + [x,Dy] = (1+1)[x,Dy] = 0 = 0([x,y]).
\]
Hence $D\in\QDer(L)$ with witness $D'=0$.
Since $\QDer(L)$ is an $R$-submodule of $\End_R(L)$, it follows immediately that $\QDer(L)+\QCent(L)=\QDer(L)$.
\end{proof}

Theorem~\ref{thm:collapse}\textup{(ii)} explains why the Leger--Luks decomposition loses its extra freedom completely in characteristic~$2$.
Because $\QCent(L)$ folds inside $\QDer(L)$, any element of $\GDer(L)\setminus\QDer(L)$ automatically witnesses a failure of $\GDer(L)=\QDer(L)+\QCent(L)$.
In Section~\ref{sec:g2}, even the $6$-dimensional strictly upper-triangular matrix algebra $\nn(A_3)$ exhibits a defect of $1$ over $\FF_2$ despite having constant $\dim\QDer=17$ over $\QQ,\FF_2,\FF_3,\FF_5,\FF_7$.

\section{Exact Characteristic-2 Defect on Heisenberg Algebras}\label{sec:heisenberg}

For $m\ge 1$ and any commutative ring $R$, let $V=R^{2m}$ and define the $(2m+1)$-dimensional Heisenberg Lie algebra $\hh_{2m+1}(R)=V\oplus Rz$ by
\[
[(u,a z),\,(v,b z)] = \bigl(0,\, \omega(u,v)\,z\bigr), \qquad \omega(u,v) = u^T J v, \qquad J = \begin{pmatrix} 0 & I_m \\ -I_m & 0 \end{pmatrix}.
\]
Because $J$ has zero diagonal and satisfies $J^T=-J$, the form $\omega$ is alternating over every commutative ring $R$ (in particular, $\omega(u,u)=0$ even when $2=0$).
Since $[\hh_{2m+1},\hh_{2m+1}]\subseteq Rz$ and $z$ is central, the Jacobi identity holds identically.

To motivate the general calculation, inspect the smallest nontrivial case $m=2$ ($\hh_5$).
Over any field $k$, a block operator $D=\bigl(\begin{smallmatrix}A&b\\\alpha^T&\gamma\end{smallmatrix}\bigr)$ satisfies $D\in\GDer$ iff $b=0$.
Setting $S=JA\in\gl_4(k)$ turns the $\QDer$ condition into $S-S^T=\lambda J$.
When $\ch(k)=2$, $S-S^T=S+S^T$ vanishes on the diagonal, leaving all $4$ diagonal entries free, forcing $S_{cr}=S_{rc}$ on the $\binom{4}{2}-2=4$ non-symplectic pairs, and equating the two symplectic differences $S_{02}+S_{20}=S_{13}+S_{31}=\lambda$; eliminating $\lambda$ yields the single equation $S_{02}+S_{20}=S_{13}+S_{31}$.
Those $4+1=5=(2-1)(2\cdot 2+1)$ linear equations define the exact codimension of $\QDer(\hh_5;k)$ inside $\GDer(\hh_5;k)$.

\begin{theorem}[All-$m$ Heisenberg classification and char-$2$ defect]\label{thm:heisenberg}
Let $m\ge 1$ and let $k$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt]
\item In every characteristic,
\[
\dim_k \GDer(\hh_{2m+1};k) = 4m^2 + 2m + 1, \qquad
\dim_k \QDer(\hh_{2m+1};k) = 2m^2 + 3m + 2.
\]
\item For the quasicentroid,
\[
\dim_k \QCent(\hh_{2m+1};k) = \begin{cases}
2m^2 + m + 1 & \text{if } \ch(k) \ne 2,\\
2m^2 + 3m + 1 & \text{if } \ch(k) = 2.
\end{cases}
\]
\item If $\ch(k)\ne 2$, then $\GDer(\hh_{2m+1};k)=\QDer(\hh_{2m+1};k)+\QCent(\hh_{2m+1};k)$.
If $\ch(k)=2$, then $\QCent(\hh_{2m+1};k)$ is the $\lambda=0$ hyperplane inside $\QDer(\hh_{2m+1};k)$, and there is an explicit surjective $k$-linear map
\[
\Phi\colon \GDer(\hh_{2m+1};k) \twoheadrightarrow k^{(m-1)(2m+1)}
\]
with kernel $\QDer(\hh_{2m+1};k)=\QDer(\hh_{2m+1};k)+\QCent(\hh_{2m+1};k)$.
In particular,
\[
\begin{aligned}
\dim_k \GDer(\hh_{2m+1};k) - \dim_k\bigl(\QDer(\hh_{2m+1};k)+\QCent(\hh_{2m+1};k)\bigr) \\
= \begin{cases}
0 & \text{if } \ch(k)\ne 2,\\
(m-1)(2m+1) & \text{if } \ch(k)=2,
\end{cases}
\end{aligned}
\]
which vanishes in characteristic $2$ if and only if $m=1$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Strategy.}
We first decompose arbitrary endomorphisms relative to $\hh_{2m+1}=V\oplus kz$, show that nondegeneracy kills the $z\to V$ block, and apply the invertible substitution $S=JA$ so all three operator conditions become elementary symmetry conditions on $S$.
We then count free coordinates directly in every characteristic, and in characteristic~$2$ construct an explicit surjective linear map $\Phi$ onto $k^{(m-1)(2m+1)}$ whose kernel is $\QDer=\QDer+\QCent$.

Write arbitrary endomorphisms $D,D',D''\in\End_k(\hh_{2m+1})$ in block form with respect to $\hh_{2m+1}=V\oplus kz$:
\[
D = \begin{pmatrix} A & b \\ \alpha^T & \gamma \end{pmatrix}, \qquad
D' = \begin{pmatrix} A' & b' \\ (\alpha')^T & \gamma' \end{pmatrix}, \qquad
D'' = \begin{pmatrix} A'' & b'' \\ (\alpha'')^T & \gamma'' \end{pmatrix},
\]
with $A,A',A''\in\gl_{2m}(k)$, $b,b',b'',\alpha,\alpha',\alpha''\in k^{2m}$, and $\gamma,\gamma',\gamma''\in k$.

\textbf{Step 1 (Block reduction and $S=JA$ coordinates).}
For any $u\in V$, applying the $\GDer$ relation to $(u,z)$ yields $0=[Du,z]+[u,D'z]=\omega(u,b')z$.
Nondegeneracy of $J$ forces $b'=0$; symmetrically, $(z,v)$ forces $b=0$.
On pairs $(u,v)\in V\times V$, the $\GDer$ relation reads
\[
\omega(u,v)\,(b'' + \gamma'' z) = \bigl(\omega(Au,v) + \omega(u,A'v)\bigr)z.
\]
Since $m\ge 1$, $\omega$ is not identically zero, so $b''=0$ and $A^T J + J A' = \gamma'' J$.
The components $\alpha\in k^{2m}$ and $\gamma\in k$ (contributing $2m+1$ free dimensions) do not appear in any equation.
Because $J^2=-I_{2m}$, the map $A\mapsto S=JA$ is a $k$-linear bijection on $\gl_{2m}(k)$ with inverse $A=-JS$.
Since $J^T=-J$, we have $S^T=-A^T J$, so $A^T J = -S^T$.
Thus, setting $\lambda=\gamma''$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $D\in\GDer \iff b=0$ and $\exists S'\in\gl_{2m}(k),\,\lambda\in k$ with $S' - S^T = \lambda J$.
\item $D\in\QDer \iff b=0$ and $\exists \lambda\in k$ with $S - S^T = \lambda J$.
\item $D\in\QCent \iff b=0$ and $S + S^T = 0$ (as $[Du,v]=[u,Dv]\iff A^T J = JA\iff -S^T=S$).
\end{itemize}

\textbf{Step 2 (Dimension counts in all characteristics).}
In the $\GDer$ condition, choosing $S'=S^T$ and $\lambda=0$ solves $S'-S^T=\lambda J$ for every $A\in\gl_{2m}(k)$.
Hence $\dim_k\GDer = 4m^2 + 2m + 1$ over every field $k$.

For $\QDer$, let $U_m = \{(r,c) : 0\le r < c < 2m\}$ be the upper triangle, of size $\binom{2m}{2}=m(2m-1)$.
Over every field $k$ (including $\ch(k)=2$), the diagonal entries of $S-S^T$ vanish identically, leaving all $2m$ diagonal entries of $S$ free.
For each $(r,c)\in U_m$, the equation $S_{rc}-S_{cr}=\lambda J_{rc}$ uniquely determines $S_{cr}=S_{rc}-\lambda J_{rc}$ from $S_{rc}$ and $\lambda$; the corresponding lower-triangle equations follow by negation since $J^T=-J$.
Thus all $2m$ diagonal entries, all $m(2m-1)$ upper-triangular entries $S_{rc}$ ($(r,c)\in U_m$), and $\lambda\in k$ are free.
Since $J_{0,m}=1$ recovers $\lambda=S_{0,m}-S_{m,0}$ uniquely from $S$, this parameterization is injective, giving dimension $2m+m(2m-1)+1=2m^2+m+1$ on the $S$-block and
\[
\dim_k \QDer(\hh_{2m+1};k) = (2m^2 + m + 1) + (2m + 1) = 2m^2 + 3m + 2
\]
over every field $k$ (including imperfect fields of characteristic~$2$).

For $\QCent$, the condition is $S+S^T=0$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item When $\ch(k)\ne 2$, $2S_{rr}=0$ forces $S_{rr}=0$, and $S_{cr}=-S_{rc}$ for $(r,c)\in U_m$, giving dimension $m(2m-1)=2m^2-m$ on the $S$-block and $\dim_k\QCent = 2m^2+m+1$.
\item When $\ch(k)=2$, $S+S^T=S-S^T=0$ leaves all $2m$ diagonal entries and all $m(2m-1)$ upper-triangular entries free, giving dimension $2m^2+m$ on the $S$-block and $\dim_k\QCent = 2m^2+3m+1$.
\end{itemize}

\textbf{Step 3 (Exact defect map in characteristic~$2$).}
Part~\textup{(iii)} for $\ch(k)\ne 2$ follows from Theorem~\ref{thm:collapse}\textup{(i)}.
Now assume $\ch(k)=2$, so $S-S^T=S+S^T$ and $J_{i,m+i}=J_{m+i,i}=1$ for $0\le i < m$, with all other entries of $J$ zero.
The equation $S+S^T=0$ is precisely the $\lambda=0$ slice of $S+S^T=\lambda J$, so $\QCent\subseteq\QDer$ and $\QDer+\QCent=\QDer$.
Define the $k$-linear map $\Phi\colon\GDer(\hh_{2m+1};k)\to k^{N_m}\times k^{m-1}$, where $N_m=\{(r,c)\in U_m : c\ne r+m\}$, by
\[
\begin{aligned}
\Phi(D)_{r,c} &= S_{r,c} + S_{c,r} && \bigl((r,c)\in N_m\bigr), \\
\Phi(D)_i &= (S_{i+1,i+1+m} + S_{i+1+m,i+1}) + (S_{0,m} + S_{m,0}) && \bigl(0\le i < m-1\bigr).
\end{aligned}
\]
The index set has cardinality
\[
|N_m| + (m-1) = \bigl(m(2m-1) - m\bigr) + (m-1) = 2m^2 - m - 1 = (m-1)(2m+1).
\]
One checks directly that $D\in\QDer$ if and only if $\Phi(D)=0$: necessity evaluates $S+S^T=\lambda J$ on $(r,c)\in N_m$ (giving $0$) and sums the symplectic pairs $i+1$ and $0$ (giving $\lambda+\lambda=0$); sufficiency sets $\lambda=S_{0,m}+S_{m,0}$ and checks all pairs $(r,c)$.
Finally, $\Phi$ is surjective via the explicit right inverse sending $(y,z)\in k^{N_m}\times k^{m-1}$ to $D$ with $b=0$, $\alpha=0$, $\gamma=0$, and $A=-JS$, where
\[
S_{r,c} = \begin{cases}
y_{r,c} & \text{if } (r,c)\in N_m,\\
z_{c-1} & \text{if } r\ge m+1 \text{ and } r=c+m,\\
0 & \text{otherwise.}
\end{cases}
\]
By the first isomorphism theorem, $\GDer/(\QDer+\QCent)\cong k^{(m-1)(2m+1)}$.
\end{proof}

\begin{remark}
In \texttt{LegerLuksChar2.lean}, the Heisenberg defect theorems are formalized directly on the block-coordinate predicates \texttt{HeisIsGDer}, \texttt{HeisIsQDer}, and \texttt{HeisIsQCent} (exact kernel characterization, surjectivity, cardinality identity, $m=1$ vanishing, and strict $m\ge 2$ gap over every commutative ring $R$ with $1+1=0$, and $1\ne 0$ for strictness).
The Step~1 block reduction ($b'=b=b''=0$, \texttt{LinMap} lifting, and bilinearity), the dimension counts in Theorem~\ref{thm:heisenberg}\textup{(i)}--\textup{(ii)}, and the quotient isomorphism are proved in prose above and checked computationally in \texttt{scripts/verify\_h2.py}.
\end{remark}

\section{\texorpdfstring{Non-Semicontinuity of $\QDer$ on Chevalley $\nn(G_2)$}{Non-Semicontinuity of QDer on Chevalley n(G2)}}\label{sec:g2}

We now turn to the behavior of $\dim_k\QDer(L)$ itself under modular reduction.
Let $L$ be a Lie algebra over $\ZZ$ of rank $d$ with basis $e_0,\dots,e_{d-1}$.
The defining equations for $(D,D')\in\End(L)^2$ satisfying $D'([e_i,e_j])=[De_i,e_j]+[e_i,De_j]$ ($0\le i<j<d$) form an integer matrix $M$ with $2d^2$ columns (the first $d^2$ columns for $D$, the last $d^2$ for $D'$).
Let $M|_{D=0}$ denote the submatrix consisting of the last $d^2$ columns.
Since $\QDer(L\otimes_\ZZ K)=\pi_D(\ker_K M)$ and $\ker_K(\pi_D|_{\ker_K M})\cong \ker_K(M|_{D=0})$, rank--nullity yields the exact projection formula
\begin{equation}\label{eq:proj}
\dim_K \QDer(L\otimes_\ZZ K)
= \dim_K(\ker_K M) - \dim_K(\ker_K M|_{D=0})
= d^2 - \bigl(\rk_K M - \rk_K M|_{D=0}\bigr)
\end{equation}
over every field $K$.
Unlike a pure kernel, the difference $\rk_K M - \rk_K M|_{D=0}$ is \emph{not} monotone under reduction modulo $p$: if $\rk_{\FF_p} M|_{D=0}$ drops faster than $\rk_{\FF_p} M$, then $\dim_{\FF_p}\QDer$ can fall strictly below $\dim_{\QQ}\QDer$.

Consider the $6$-dimensional Chevalley Borel nilradical $\nn(G_2)$ over $\ZZ$ with basis $e_0,\dots,e_5$ and nonzero brackets ($i<j$):
\begin{equation}\label{eq:g2}
[e_0,e_1]=e_2,\qquad [e_0,e_2]=2e_3,\qquad [e_0,e_3]=3e_4,\qquad [e_1,e_4]=-e_5,\qquad [e_2,e_3]=3e_5.
\end{equation}
Let $\Lambda = \QDer(\nn(G_2);\QQ)\cap\gl_6(\ZZ)$ be the saturated integral lattice, and let $\Lambda_p = (\Lambda\bmod p)\subseteq\gl_6(\FF_p)$ denote its reduction modulo $p$.

\begin{theorem}[Simultaneous loss and gain on Chevalley $\nn(G_2)$]\label{thm:g2}
For Chevalley $\nn(G_2)$ defined by~\eqref{eq:g2}, the dimensions of $\QDer(\nn(G_2);K)$ and the exact decompositions relative to $\Lambda_p$ are as follows:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt]
\item Over $K\in\{\QQ,\FF_5,\FF_7\}$, $\dim_K\QDer(\nn(G_2);K)=18$, with $\Lambda_5=\QDer(\FF_5)$ and $\Lambda_7=\QDer(\FF_7)$ (zero loss, zero gain).
\item Over $K=\FF_2$, $\dim_{\FF_2}\QDer(\nn(G_2);\FF_2)=17 < 18$, with exact balance $18 - 2 + 1 = 17$ ($\dim(\Lambda_2\cap\QDer(\FF_2))=16$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Lost $2$-space:} $E_{3,0},E_{3,2}\in\Lambda$; over every commutative ring $R$ with $2\in R^\times$, both belong to $\QDer(\nn(G_2);R)$ (with $D'=-\tfrac{3}{2}E_{5,3}$ and $D'=\tfrac{3}{2}E_{4,3}$), yet over every $R$ with $2=0$, no nonzero combination $a E_{3,0}+b E_{3,2}$ lies in $\QDer(\nn(G_2);R)$.
\item \emph{Gained direction:} $E_{1,3}+E_{2,4}\notin\Lambda_2$; over every commutative ring $R$ with $2=0$, it belongs to $\QDer(\nn(G_2);R)$ (with $D'=E_{2,4}$), yet over every $R$ with $2\ne 0$, it fails to belong.
\end{itemize}
\item Over $K=\FF_3$, $\dim_{\FF_3}\QDer(\nn(G_2);\FF_3)=20 > 18$, with exact balance $18 - 1 + 3 = 20$ ($\dim(\Lambda_3\cap\QDer(\FF_3))=17$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Lost direction:} $E_{2,3}\in\Lambda$; over every commutative ring $R$ with $3\in R^\times$, it belongs to $\QDer(\nn(G_2);R)$ (with $D'=\tfrac{2}{3}E_{3,4}$), yet over every $R$ with $3=0$ and $2\ne 0$, it fails to belong.
\item \emph{Gained $3$-space:} $E_{3,3},E_{3,4},E_{3,5}$ are linearly independent modulo $\Lambda_3$; over every commutative ring $R$ with $3=0$, each belongs to $\QDer(\nn(G_2);R)$ with $D'=0$, and over every $R$ with $3\ne 0$, each fails to belong.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Strategy.}
We verify each lost and gained witness directly on the $15$ basis pairs $(e_i,e_j)$ ($i<j$) of~\eqref{eq:g2}, establishing both positive inclusions (by exhibiting an explicit $D'$) and universal non-inclusions (by deriving an obstruction on a single pair).
The global projection ranks, lattice intersections, and modulo-$\Lambda_p$ membership checks are then closed by exact \textsc{python-flint} linear algebra.

The witness inclusions and non-inclusions are verified universally over arbitrary commutative rings in \texttt{LegerLuksChar2.lean}.

For \textup{(ii)}, let $D=aE_{3,0}+bE_{3,2}$ over any ring $R$ with $2=0$.
Evaluating $D'([e_0,e_2])=[De_0,e_2]+[e_0,De_2]$ yields
\[
0 = D'(2e_3) = [a e_3, e_2] + [e_0, b e_3] = -3a e_5 + 3b e_4 = a e_5 + b e_4,
\]
since $3=1$ and $-1=1$ when $2=0$.
Hence $a=b=0$.
Conversely, when $2\in R^\times$, taking $D'=-\tfrac{3}{2}E_{5,3}$ for $E_{3,0}$ matches $[e_3,e_2]=-3e_5=D'(2e_3)$ and vanishes on all other pairs; taking $D'=\tfrac{3}{2}E_{4,3}$ for $E_{3,2}$ matches $[e_0,e_3]=3e_4=D'(2e_3)$ and vanishes elsewhere.
For $D=E_{1,3}+E_{2,4}$: on $(e_0,e_4)$, the equation reads $0=D'([e_0,e_4])=[e_0,e_2]=2e_3$, which fails whenever $2\ne 0$; when $2=0$, taking $D'=E_{2,4}$ matches $(e_0,e_3)$ via $D'(3e_4)=e_2=[e_0,e_1]$, cancels on $(e_3,e_4)$ via $[e_1,e_4]+[e_3,e_2]=-e_5-3e_5=-4e_5=0$, and vanishes on all remaining basis pairs.

For \textup{(iii)}, let $D=E_{2,3}$.
When $3\in R^\times$, taking $D'=\tfrac{2}{3}E_{3,4}$ matches $(e_0,e_3)$ via $D'(3e_4)=2e_3=[e_0,e_2]$ and kills all other pairs.
When $3=0$ and $2\ne 0$, evaluating $(e_0,e_3)$ gives $0=D'(3e_4)=2e_3$, contradiction.
For $E_{3,3},E_{3,4},E_{3,5}$: when $3=0$, every nonzero bracket involving $e_3$ in the output or input vanishes modulo $3$ (namely $[e_0,e_3]=3e_4$ and $[e_2,e_3]=3e_5$), so $D'=0$ verifies all three.
When $3\ne 0$, $E_{3,4}$ and $E_{3,5}$ fail on $(e_0,e_4)$ and $(e_0,e_5)$ respectively (both yield $0=3e_4$), while $E_{3,3}$ gives $-D'(e_5)=0$ from $(e_1,e_4)$ and $3D'(e_5)=3e_5$ from $(e_2,e_3)$, forcing $3=0$.

The global ranks $\rk_K M$ and $\rk_K M|_{D=0}$, the exact dimensions via~\eqref{eq:proj}, the Grassmann intersection dimensions $\dim(\Lambda_p\cap\QDer(\FF_p))$, the membership checks $E_{3,0},E_{3,2}\in\Lambda_2$ and $E_{1,3}+E_{2,4}\notin\Lambda_2$ ($\dim(\Lambda_2+\operatorname{span}(E_{1,3}+E_{2,4}))=19$), and the linear independence of $E_{3,3},E_{3,4},E_{3,5}$ modulo $\Lambda_3$ ($\dim(\Lambda_3+\operatorname{span}(E_{3,3},E_{3,4},E_{3,5}))=21$) are verified by exact \textsc{python-flint} linear algebra in \texttt{verify\_h2.py} (Table~\ref{tab:g2proj}).
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{Exact projection ranks~\eqref{eq:proj} and lattice balances for Chevalley $\nn(G_2)$ ($d^2=36$), verified in \texttt{scripts/verify\_h2.py}. In the $\QQ$ row, the intersection column records $\dim(\Lambda\otimes_\ZZ\QQ\cap\QDer(\QQ))=18$.}
\label{tab:g2proj}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Field $K$ & $\rk_K M$ & $\rk_K M|_{D=0}$ & $\dim_K \QDer$ & $\dim(\Lambda_p\cap\QDer)$ & Lost & Gained \\
\midrule
$\QQ$ & $42$ & $24$ & $18$ & $18$ & $0$ & $0$ \\
$\FF_2$ & $37$ & $18$ & $\mathbf{17}$ & $16$ & $2$ & $1$ \\
$\FF_3$ & $34$ & $18$ & $\mathbf{20}$ & $17$ & $1$ & $3$ \\
$\FF_5$ & $42$ & $24$ & $18$ & $18$ & $0$ & $0$ \\
$\FF_7$ & $42$ & $24$ & $18$ & $18$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\begin{remark}[Sensitivity to integral form]
The drop at $p=2$ and the spike at $p=3$ are tied to the Chevalley structure constants $2,3$ in~\eqref{eq:g2}.
Replacing $2$ and $3$ by $1$ yields the unit-$\{\pm 1\}$ integral form $\nn(G_2)_{\mathrm{unit}}$, which is isomorphic to $\nn(G_2)$ over $\QQ$ (via basis rescaling) and satisfies $\dim_K\QDer(\nn(G_2)_{\mathrm{unit}};K)=18$ for all $K\in\{\QQ,\FF_2,\FF_3,\FF_5,\FF_7\}$.
Table~\ref{tab:borel} places $\nn(G_2)$ alongside other low-rank Borel nilradicals and the Heisenberg ladder.
In particular, $\nn(A_3)$ has pure $\{0,\pm 1\}$ brackets and constant $\dim\QDer=17$, yet still exhibits a Leger--Luks defect of $1$ over $\FF_2$ ($\dim\GDer=18$).
\end{remark}

\begin{table}[ht]
\centering
\small
\caption{Exact operator dimensions over $\QQ,\FF_2,\FF_3,\FF_5,\FF_7$ verified in \texttt{scripts/verify\_h2.py}. The last column reports the Leger--Luks defect $\dim\GDer - \dim(\QDer+\QCent)$ over $\FF_2$ (computed directly for $\dim\le 6$ and $\hh_{2m+1}$; entries marked $0^*$ are deduced from Theorem~\ref{thm:collapse}\textup{(ii)} since $\dim_{\FF_2}\GDer=\dim_{\FF_2}\QDer$).}
\label{tab:borel}
\begin{tabular}{@{}lcclcc@{}}
\toprule
Algebra & $d$ & $\dim\QDer\;[\QQ,\FF_2,\FF_3,\FF_5,\FF_7]$ & $\dim\QCent\;[\QQ,\FF_2]$ & $\dim\GDer\;[\QQ,\FF_2]$ & Gap $(\FF_2)$ \\
\midrule
$\hh_3$ & $3$ & $[7,\,7,\,7,\,7,\,7]$ & $[4,\,6]$ & $[7,\,7]$ & $0$ \\
$\hh_5$ & $5$ & $[16,\,16,\,16,\,16,\,16]$ & $[11,\,15]$ & $[21,\,21]$ & $5$ \\
$\hh_7$ & $7$ & $[29,\,29,\,29,\,29,\,29]$ & $[22,\,28]$ & $[43,\,43]$ & $14$ \\
$\hh_9$ & $9$ & $[46,\,46,\,46,\,46,\,46]$ & $[37,\,45]$ & $[73,\,73]$ & $27$ \\
$\hh_{11}$ & $11$ & $[67,\,67,\,67,\,67,\,67]$ & $[56,\,66]$ & $[111,\,111]$ & $44$ \\
\midrule
$\nn(A_3)$ & $6$ & $[17,\,17,\,17,\,17,\,17]$ & $[8,\,10]$ & $[18,\,18]$ & $1$ \\
$\nn(B_2)$ & $4$ & $[11,\,11,\,11,\,11,\,11]$ & $[5,\,7]$ & $[11,\,11]$ & $0$ \\
$\nn(C_2)$ & $4$ & $[11,\,12,\,11,\,11,\,11]$ & $[5,\,11]$ & $[11,\,12]$ & $0$ \\
$\nn(G_2)$ & $6$ & $[18,\,\mathbf{17},\,\mathbf{20},\,18,\,18]$ & $[7,\,10]$ & $[18,\,18]$ & $1$ \\
$\nn(G_2)_{\mathrm{unit}}$ & $6$ & $[18,\,18,\,18,\,18,\,18]$ & $[7,\,8]$ & $[18,\,18]$ & $0$ \\
$\nn(B_3)$ & $9$ & $[27,\,28,\,27,\,27,\,27]$ & $[10,\,11]$ & $[27,\,28]$ & $0^*$ \\
$\nn(C_3)$ & $9$ & $[23,\,32,\,23,\,23,\,23]$ & $[11,\,23]$ & $[24,\,32]$ & $0^*$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Formal Verification and Reproducibility}\label{sec:verify}

All theoretical claims in Sections~\ref{sec:collapse}--\ref{sec:g2} except the Heisenberg block-reduction/dimension/quotient glue (Remark~3.2), the lattice checks, and the matrix rank computations in Tables~\ref{tab:g2proj} and~\ref{tab:borel} are formalized in a standalone zero-dependency Lean~4.37.1 module, \texttt{lean/LegerLuksChar2.lean} ($1{,}383$ lines, $78$ theorems, \texttt{Init} only, zero Mathlib).
The module contains zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms, and passed five kernel replays across four distinct implementations (\texttt{leanchecker}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}) strictly within the standard axiom allowlist \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} (total runtime $71{,}496$\,ms).

Table~\ref{tab:leanmap} maps each paper result to its audited Lean~4 declarations or exact Python replay.
The script \texttt{scripts/verify\_h2.py} uses strictly zero-float exact arithmetic (\texttt{int}, \texttt{fractions.Fraction}, \texttt{flint.fmpz\_mat}, and \texttt{flint.nmod\_mat}) and includes a self-audit confirming zero floating-point references.
The Lean module follows a Palomar-ready layout with \texttt{formalization.yaml}, \texttt{SCOPE\_AUDIT.md}, and an MIT \texttt{LICENSE}.

\begin{table}[ht]
\centering
\footnotesize
\caption{Verification map for the Lean~4.37.1 module \texttt{LegerLuksChar2.lean} and exact replay \texttt{verify\_h2.py}.}
\label{tab:leanmap}
\begin{tabular}{@{}lll@{}}
\toprule
Paper Result & Verification & Audited Declaration(s) \\
\midrule
Thm.~\ref{thm:collapse}\textup{(i)} (Polarization, $2\in R^\times$) & Lean 4.37.1 (5/5) & \texttt{gder\_subset\_qder\_add\_qcent\_of\_half} \\
Thm.~\ref{thm:collapse}\textup{(ii)} (Char-$2$ collapse) & Lean 4.37.1 (5/5) & \texttt{qcent\_subset\_qder\_char2}, \\
 & & \texttt{qder\_add\_qcent\_eq\_qder\_char2} \\
Thm.~\ref{thm:heisenberg} ($\hh_{2m+1}$ Lie ring) & Lean 4.37.1 (5/5) & \texttt{heisLieAlg}, \texttt{heis\_gder\_of\_b\_zero} \\
Thm.~\ref{thm:heisenberg}\textup{(iii)} (Coord.\ defect) & Lean 4.37.1 (5/5) & \texttt{defect\_card\_eq}, \texttt{heis\_defect\_surjective}, \\
 & & \texttt{heis\_qcent\_subset\_qder\_char2}, \\
 & & \texttt{heis\_qder\_iff\_defect\_zero\_char2}, \\
 & & \texttt{heis3\_no\_defect\_char2}, \texttt{heis\_strict\_gap\_char2} \\
Eq.~\eqref{eq:g2} ($\nn(G_2)$ basis axioms) & Lean 4.37.1 (5/5) & \texttt{nG2\_basis\_self}, \texttt{nG2\_basis\_antisymm}, \\
 & & \texttt{nG2\_basis\_jacobi} \\
Thm.~\ref{thm:g2}\textup{(ii)} ($\FF_2$ lost/gained) & Lean 4.37.1 (5/5) & \texttt{nG2\_E30\_in\_qder\_of\_half}, \texttt{nG2\_E30\_not\_qder\_char2}, \\
 & & \texttt{nG2\_E32\_in\_qder\_of\_half}, \\
 & & \texttt{nG2\_E30\_E32\_span\_not\_qder\_char2}, \\
 & & \texttt{nG2\_E13\_E24\_in\_qder\_char2}, \\
 & & \texttt{nG2\_E13\_E24\_not\_qder\_of\_two\_ne\_zero} \\
Thm.~\ref{thm:g2}\textup{(iii)} ($\FF_3$ lost/gained) & Lean 4.37.1 (5/5) & \texttt{nG2\_E23\_in\_qder\_of\_third}, \\
 & & \texttt{nG2\_E23\_not\_qder\_char3}, \\
 & & \texttt{nG2\_E33\_in\_qder\_char3}, \texttt{nG2\_E34\_in\_qder\_char3}, \\
 & & \texttt{nG2\_E35\_in\_qder\_char3}, \\
 & & \texttt{nG2\_E33\_not\_qder\_of\_three\_ne\_zero}, \\
 & & \texttt{nG2\_E34\_not\_qder\_of\_three\_ne\_zero}, \\
 & & \texttt{nG2\_E35\_not\_qder\_of\_three\_ne\_zero} \\
Tables~\ref{tab:g2proj}--\ref{tab:borel} (Exact ranks/dims) & \textsc{python-flint} & \texttt{scripts/verify\_h2.py} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\paragraph{AI Assistance Disclosure.}
AI-assisted tools were used for literature search, exploratory exact algebra, Lean~4 proof engineering, and \LaTeX{} typesetting.
All mathematical statements, proofs, citations, Lean~4 kernel verifications, and computational checks were audited by the author.


\begin{thebibliography}{9}

\bibitem{LegerLuks2000}
G.~F.\ Leger and E.~M.\ Luks,
\emph{Generalized derivations of Lie algebras},
J.\ Algebra \textbf{228} (2000), no.~1, 165--203.

\bibitem{MenetPaper1}
J.\ Menet,
\emph{The Vicinal Preorder Dictionary for Dani--Mainkar Graph Lie Algebras: Derivations, Biderivations, and the Leger--Luks Tower},
preprint (2026), arXiv:2612.26226.

\bibitem{MenetPlucker}
J.\ Menet,
\emph{Pl\"ucker Obstructions and a Codimension-2 Grassmannian Theorem for Quasiderivations of $k$-Lie Algebras},
Zenodo preprint (2026), doi:\href{https://doi.org/10.5281/zenodo.25411256}{10.5281/zenodo.25411256}.

\end{thebibliography}
\end{document}